\documentclass[11pt]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\,\mathrm d}
\title{Separating Maxwell-equivalent photon-sphere geometries with two massive scalar fluxes}
\ifdefined\AnonymousBuild
 \author{Anonymous author}\hypersetup{pdfauthor={}}
\else
 \author{Lin Tao\\ Independent Researcher, Shanghai, China\\
 \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
 \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
 \hypersetup{pdfauthor={Lin Tao}}
\fi
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct two static spherical Einstein exteriors with a matter layer satisfying the strict dominant energy condition near the photon orbit, identical Maxwell scattering, and different photon-sphere areas. Two minimally coupled scalar masses yield a sharp order-\(h\) separation of their joint returned-energy fractions, where \(h=(\ell+1/2)^{-1}\). The calibration permits a common unknown carrier-frequency bias within each hypothesis and different biases across hypotheses. The proof compares massive reflection to a single exact optical reference, with a uniform \(o(h)\) relative error, rather than subtracting independent barrier-top errors. The measurement is full returned energy of specified flux-normalized wave packets and requires no scattering phase or finite collection-time estimate.
\end{abstract}

\section{Two matched exteriors}
Use geometric units. Let \(m(r)=M\) below \(2.8M\), with
\(m'(r)=0.01\varpi(r/M)\), where \(\varpi\) is smooth, takes values in \([0,1]\), is supported in \((2.8,3.2)\), and equals one on \([2.98,3.06]\). Define \(\nu(\infty)=0\) and \(\nu'=m/[r(r-2m)]\). Then
\[
 g_a=-e^{2\nu}\dd t^2+(1-2m/r)^{-1}\dd r^2+r^2\dd\Omega^2
\]
has stress \(\rho=m'/(4\pi r^2)\), \(p_r=0\), and \(p_t=\rho m/[2(r-2m)]\) from the static Einstein equations and conservation. Since \(m/r\le1.004/2.8<0.36\) on the layer, \(|p_t|<\rho\) wherever \(\rho>0\). The metric is vacuum at both ends, with asymptotically normalized \(t\) and a nonextremal inner horizon.

Use \(x\) defined by \(\dd x/\dd r=e^{-\nu}(1-2m/r)^{-1/2}\), and write
\[
 g_a=A_a(-\dd t^2+\dd x^2+B^2\dd\Omega^2),\qquad V_0=B^{-2}.
\]
The derivative of \(\log V_0\) in \(r\) is \(2(3m-r)/[r(r-2m)]\). Since \((r-3m)'\ge0.97\), there is exactly one nondegenerate maximum, with \(r\in[3M,3.02M]\). Set its optical coordinate to \(x=0\). Choose a smooth real bump \(\chi\) compactly supported inside the plateau, with \(\chi(0)=1\), \(\chi'(0)=0\), \(\chi''(0)\ne0\). For small nonzero fixed \(\epsilon\), let \(g_b=e^{2\epsilon\chi}g_a\). On the compact deformation support strict dominant-energy inequalities persist by continuity of the orthonormal stress components in the metric and its first two derivatives. The stress is diagonal by static spherical symmetry, although \(p_r\) need not remain zero. Off the deformation support the metrics are equal. This construction specifies an Einstein stress, not its dynamics or stability.

The optical function is common. In four spacetime dimensions the Hodge star on two-forms is conformally invariant, so source-free Maxwell evolves by the same equations in both worlds. Their horizon and exterior ports agree, with the same time and flux normalization; hence the full Maxwell scattering records agree. But their areal radii satisfy \(r_b(0)=e^\epsilon r_a(0)\), and \(A_b(0)=e^{2\epsilon}A_a(0)\). In particular the photon-sphere areas differ.

\section{Scalar packets and the separation statement}
For \(\ell+1/2=h^{-1}\), insert \(\phi=r_g(x)^{-1}u(x)Y_{\ell m}e^{-i\omega t}\) into the minimally coupled Klein--Gordon equation of mass \(\mu_j\) in metric \(g\). It gives exactly
\begin{equation}\label{eq}
 [-h^2\partial_x^2+V_0+h^2 W_{g,j}]u=E u,\quad
 E=h^2\omega^2,\qquad
 W_{g,j}=\frac{r_g''}{r_g}-\frac{V_0}{4}+\mu_j^2 A_g .
\end{equation}
Primes here denote \(x\)-derivatives. Both masses are fixed and positive, with \(\mu_2^2\ne\mu_1^2\). The areal-radius curvature term in \eqref{eq} genuinely differs: at the crest its change under the bump is \(\epsilon\chi''(0)\). We do not drop it or the angular term.

Let \(V_*=V_0(0)\), \(\Omega=\sqrt{V_*}\), \(c_*=\sqrt{-2V_0''(0)}\), and
\(G(s)=(1+\exp(2\pi s/c_*))^{-1}\). Choose a nonnegative \(w\in C_c^\infty(\mathbb R)\) of integral one and a compact interval \(I\subset\mathbb R\) of positive length. In each experiment send packets with the same incident Killing-energy spectral weight \(w(\xi)\) at \(\omega=\Omega/h+d+\xi\), with \(d\in I\) shared by both masses. The two hypotheses may have different \(d\). The frequencies lie above the outer mass thresholds for small \(h\). Impose no incoming horizon radiation. Unit-current normalization incorporates the outer momentum \(\sqrt{\omega^2-\mu_j^2}\) and the inner momentum \(\omega\); equal \(w\) means equal flux weight, not equal raw mode amplitude. For stationary scattering, current conservation and Parseval identify the full returned fraction \(\mathcal R_{g,j}\) with \(\int w(\xi)R_{g,j}(\omega)\dd\xi\), where \(R_{g,j}=1-T_{g,j}\). Long-range phases do not affect this probability.

\begin{theorem}
For the actual two-coordinate returned-energy vectors \(\mathcal R_g(d,h)\), let
\[ \Delta_h=\inf_{d,e\in I}\|\mathcal R_a(d,h)-\mathcal R_b(e,h)\|_\infty. \]
Then
\begin{equation}\label{theorem}
 \lim_{h\to0}\frac{\Delta_h}{h}
 =\frac{|(\mu_2^2-\mu_1^2)(A_a(0)-A_b(0))|}{2}\min_{d\in I}|F(d)|>0,\qquad
 F(d)=\int w(\xi)G'(2\Omega(d+\xi))\dd\xi.
\end{equation}
For deterministic absolute error at most \(\eta_h\) in each returned fraction, uniform distinction of the two hypotheses is possible precisely when \(\Delta_h>2\eta_h\).
\end{theorem}

\section{Uniform comparison to one optical reference}
Write \(R_{\rm opt}(E,h)\) for the exact reflection probability of \(V_0\). The Weber normal form of Costin, Park and Schlag \cite[Theorem~1, (10)--(11)]{CPS}, after scaling \(x=a\zeta\) with \(a=\sqrt{2V_*/(-V_0''(0))}\) and dividing energy by \(V_*\), gives
\begin{equation}\label{CPS}
 R_{\rm opt}(V_*+hs,h)=G(s)+O_{C^1_s}(h|\log h|)
\end{equation}
on compact real \(s\)-intervals. The optical tails here are inverse-square at the right (with lower-order corrections) and exponential at the left. The normalized Weber height parameter has derivative \(-1\) at the crest; current normalization removes phase factors. See also Ramond \cite{Ramond} for semiclassical line scattering at a barrier maximum.

Separate applications of \eqref{CPS} would not give subleading accuracy. Instead compare the true equation \(V_0+h^2W\) at energy \(E\) to \(V_0\) at \(E'=E-h^2W(0)\) with the \emph{same} exact reference, uniformly for \(E=V_*+hs\) on compact sets. We claim that
\begin{equation}\label{compare}
    R_W(E,h)=R_{\rm opt}(E-h^2W(0),h)+o(h).
\end{equation}

\paragraph{The two ports at fixed cuts.}
At any sufficiently small fixed cuts \(\pm\delta\), both equations are strictly allowed on the outward intervals. Let \(p\) be the corresponding positive local momentum, \(y\) its outward integral, and \(u=p^{-1/2}v\). Then \(v_{yy}+h^{-2}v=\mathcal Qv\) with
\(\mathcal Q=p''/(2p^3)-3(p')^2/(4p^4)\).
The functions \(\mathcal Q,\mathcal Q_y\) are uniformly integrable there for fixed \(\delta\). In particular the massive \(1/r\) tail changes the outgoing phase \(\int p|\dd x|\) but its derivative terms are integrable; the horizon-side terms decay exponentially. The outgoing Volterra amplitude \(v=e^{iy/h}a(y)\) obeys
\[
 a(y)=1+\frac{h}{2i}\int_y^\infty
       [e^{2i(z-y)/h}-1]\,\mathcal Q(z)a(z)\dd z .
\]
First it gives \(a-1=O_\delta(h)\), and a derivative bound follows by differentiating the integral. One integration by parts in the oscillatory integral then yields \(a(0)=1+iO_\delta(h)+O_\delta(h^2)\) with real coefficient in \(iO_\delta(h)\), and \(a'(0)=O_\delta(h)\). After a diagonal phase choice, the unit-current basis entries in \((u,h\partial_xu)\) are \(p^{-1/2}\) and \(\pm i\sqrt p-hp'/(2p^{3/2})\) up to \(O_\delta(h^2)\), with the physical \(x\)-derivative used at each end. The momenta and their \(x\)-derivatives at the cuts differ from the reference by \(O_\delta(h^2)\). Hence the endpoint frames agree to that order, without equating infinite-port phases or wave numbers.

\paragraph{Uniform bound through the crest.}
A reference unit-current left outgoing solution \(u_0\) and its conjugate form a first-order frame of determinant with modulus \(2\). On \(|x|\le\delta\) it obeys
\[
 |u_0(x)|\le C(|x|+\sqrt h)^{-1/2},
\]
with \(C\) independent of the eventual cut \(\delta\). To obtain the estimate, first use the allowed region down to \(|x|=R\sqrt h\) for a fixed sufficiently large \(R\). There \(p_0\asymp|x|\), \(p_0'=O(1)\), \(p_0''=O(1/|x|)\), and \(h\int|\mathcal Q_0|\dd y=O(R^{-2})+O(h)\). The outgoing Volterra bound gives \(|u_0|\lesssim p_0^{-1/2}\) and \(|h u_0'|\lesssim p_0^{1/2}\) on the left. In \(|x|\le R\sqrt h\), set \(X=x/\sqrt h\); the rescaled differential equation has uniformly bounded coefficients on the fixed interval. Thus \(u_0,u_{0,X}=O_R(h^{-1/4})\). Matching at its right endpoint to the right unit-current basis by the constant Wronskian gives a bounded reference transfer matrix and the same allowed-side bound on the right.

Inside the cuts, the difference of first-order systems in the reference current frame is the conjugate of the lower-left matrix unit times \(h[W(x)-W(0)]\). The Wronskian shows its norm is bounded by \(Ch|W(x)-W(0)||u_0(x)|^2\). Lipschitz regularity of \(W\) therefore bounds the integrated norm by \(Ch\delta\), with \(C\) independent of \(\delta\). Gronwall and the endpoint estimates give \(O(h\delta)+O_\delta(h^2)\) for the transfer comparison up to port phases. Reflection probability has the same error: the transfer matrices stay bounded and the unit-current transmission denominator has modulus at least one. Taking \(h\to0\) first at fixed \(\delta\), then \(\delta\to0\), proves \eqref{compare}. Using \eqref{CPS} in a difference of the same reference gives
\[
 R_W(E,h)=R_{\rm opt}(E,h)-hW(0)G'(s)+o(h).
\]
All common corrections, including the quadratic frequency-to-energy relation, remain inside the exact optical reference. This is a comparative modulus estimate, not an absolute subprincipal expansion or a phase estimate.

\section{Optimizing over two independently allowed biases}
Put \(B_h(d)=\int w(\xi)R_{\rm opt}(h^2(\Omega/h+d+\xi)^2,h)\dd\xi\).
Uniformly on \(I\),
\[
 \mathcal R_{g,j}(d,h)=B_h(d)-hW_{g,j}(0)F(d)+o(h),\qquad
 B_h'(d)=2\Omega F(d)+o(1).
\]
Here \(F\) is negative and bounded away from zero on \(I\). The first formula uses the exact carrier energy, and the second follows from \eqref{CPS} by differentiation under the fixed compact integral.

Equal biases already give distance \(O(h)\), so any minimizing pair must satisfy \(e-d=O(h)\) by the uniformly nonzero slope of \(B_h\). The difference of the two components cancels the common calibration and curvature terms. Writing \(\Delta W_j=W_{a,j}(0)-W_{b,j}(0)\), the difference between the components of the residual is
\(-h(\Delta W_2-\Delta W_1)F(d)+o(h)\), up to the choice of subtraction order. Taking half its magnitude bounds the maximum norm from below and yields the lower limit in \eqref{theorem}. For the upper limit choose \(d\) at a minimum of \(|F|\), moving it into the interval by \(\sqrt h\) if it lies at an endpoint. Then take
\[
         e=d-\frac{h(\Delta W_1+\Delta W_2)}{4\Omega}.
\]
It remains in \(I\); the two leading component residuals are equal and opposite. Since
\(\Delta W_2-\Delta W_1=(\mu_2^2-\mu_1^2)(A_a(0)-A_b(0))\),
this gives equality in \eqref{theorem}. Both model-record sets are compact for each small \(h\). The \(\ell^\infty\) error neighborhoods intersect exactly when the distance is at most \(2\eta_h\), by midpoint interpolation between closest records. This proves the noise assertion.

\section{Relation to known results and limits}
AlShehri \cite[Theorems~1--2 and Sec.~10.5]{Al} establishes the close null-optical degeneracy, distinguishes conformally coupled massless blindness from the curvature potential of a minimally coupled massless scalar, and does not treat the two massive fluxes used here. We do not claim a new Maxwell blindness mechanism. The present discrimination uses the \(\mu_j^2A_g\) terms for two distinct masses and removes their shared curvature term, allowing a separate carrier bias for each conformal hypothesis. The barrier profile itself is standard semiclassical scattering \cite{CPS,Ramond}; eikonal and subleading greybody formulas and their ringdown relations are treated by Konoplya and Zhidenko \cite{KZ1,KZ2}. The result here is the comparative \(o(h)\) bound and sharp jointly calibrated intensity separation on an explicit Einstein pair.

The hypotheses are fixed exteriors and the fields are ideal test fields. No actual particle species, access to a calibrated instrument, certainty of a hardware gain, finite collection time, or material stability is assumed. The theorem is not an inversion result for arbitrary spherical geometries or arbitrary calibration models.

\section*{AI and data disclosures}
The author formulated the research questions and directed the research.
The AI assistant carried out the research and drafted most of the manuscript under the author's direction.
The author personally checked and understood some, but not all, parts of the work.

No external datasets were used or generated. The model assumptions and inputs are specified in the article.

\end{document}